\documentclass[a4paper,reqno,11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xurl,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\HH}{\mathbb H}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\SL}{SL}

\title[Modular values and Bertrand's conjectures]
{Modular values, logarithms, and Bertrand's conjectures}

\author[Q.~Tang]{Quanyu Tang}
\address{School of Mathematical Sciences, University of Science and Technology of China, Hefei 230026, P. R. China}
\email{tangquanyu827@gmail.com}

\author[L.~Wu]{Lei Wu}
\address{School of Mathematics, Sichuan University, Chengdu 610064, P. R. China}
\email{leiwu0829@163.com}

\author[S.~Xu]{Shenhao Xu}
\address{Technical College for the Deaf, Tianjin University of Technology, Tianjin, P. R. China}
\email{shenhaoxu7172@stud.tjut.edu.cn}

\begin{document}

\begin{abstract}
Assuming the finite-precision comparison theorem of OpenAI,
we give independent proofs of both of Bertrand's conjectures
on modular values. More generally, we establish joint
algebraic independence results for modular values, their
derivatives, and logarithms of algebraic numbers, together
with a quantitative measure of algebraic independence.
\end{abstract}

\maketitle

\section{Introduction}

Let $\HH$ be the upper half-plane, let $j$ denote the classical
modular invariant, and write
\[
 q=e^{2\pi i\tau},\qquad
 J(q)=j(\tau)=q^{-1}+744+196884q+\cdots,
 \qquad D=q\frac{d}{dq}.
\]
We fix the algebraic closure $\Qbar$ of $\Q$ in $\C$.
Throughout the paper an algebraic argument of $J$ means an
element $q\in\Qbar$ with $0<|q|<1$.

The arithmetic of modular values at algebraic arguments
has its origins in transcendence questions posed by Mahler
in the complex setting and by Manin in the $p$-adic setting.
Bertrand's work on Eisenstein series and Tate curves
\cite{Bertrand76,Bertrand78}
provided early results in this direction.
Barr\'e-Sirieix, Diaz, Gramain and Philibert
\cite[Theorem~(i)]{BDGP}
proved that $J(q)$ is transcendental at every algebraic
argument.
Nesterenko's theorem
\cite[Theorem~1 and Corollary~2]{Nesterenko}
subsequently established the algebraic independence of
$J(q),DJ(q),D^2J(q)$ at such an argument.
Equivalently, the values of the normalized Eisenstein
series of weights $2,4,6$ are algebraically independent,
by the classical differential identities of Ramanujan
\cite[Section~7, equation~(30)]{Ramanujan}.
We refer to Waldschmidt's Bourbaki exposition
\cite{Waldschmidt97} for the development of these results.

A natural question is whether algebraic independence
persists when several algebraic arguments are considered
simultaneously.
Bertrand formulated two conjectures in this direction
\cite[Section~5, Conjectures~1 and~2]{Bertrand97}.
Their connections with the four exponentials conjecture
were studied by Diaz \cite[Sections~I--II]{Diaz97};
see also \cite{Diaz00} for the relation between the
elliptic and modular formulations of transcendence
problems.
We recall the two conjectures as recorded in
\cite[Conjectures~3.24 and~3.25]{Waldschmidt04};
see also \cite[Chapter~1, Section~4 and Chapter~2,
Section~4]{NP} for further background.
Two nonzero complex numbers $q,q'$ are called multiplicatively
dependent if
$q^a(q')^b=1$ for some
$(a,b)\in\Z^2\setminus\{(0,0)\}$.

\begin{conjecture}\label{conj:derivatives}
Let $n\geq2$ and let $q_1,\ldots,q_n$ be algebraic arguments.
If the $3n$ numbers $D^mJ(q_i)$,
$1\leq i\leq n$, $0\leq m\leq2$, are algebraically
dependent over $\Q$, then there exist distinct indices
$i,j$ such that $q_i$ and $q_j$ are multiplicatively
dependent.
\end{conjecture}

For $s\geq1$, let $\Phi_s(X,Y)\in\Z[X,Y]$ denote the classical
modular polynomial for cyclic isogenies of degree $s$, with
$\Phi_1(X,Y)=X-Y$.

\begin{conjecture}\label{conj:values}
Let $q_1,q_2$ be algebraic arguments.
If an irreducible polynomial $P\in\Q[X,Y]$ satisfies
\[
 P(J(q_1),J(q_2))=0,
\]
then $q_1,q_2$ are multiplicatively dependent and
$P=c\Phi_s$ for some $s\geq1$ and $c\in\Q^\times$.
\end{conjecture}

In this note we deduce both conjectures from the
finite-precision comparison theorem stated in
\cite[Theorem~7.6(ii)]{OpenAI}.
We take this result as our starting point and do not
reproduce its proof here.

The relation between period conjectures and the
transcendence of modular values has a substantial history.
In particular, Bertolin
\cite[Theorem~1.2]{Bertolin} established the equivalence
between the generalized Grothendieck period conjecture
for a class of $1$-motives and an elliptico-toric
transcendence conjecture, and formulated a related modular
conjecture in \cite[Remark~1.4(2)]{Bertolin}.
The period inequality underlying our main result is
consistent with this framework and can also be deduced
from the corresponding generalized period conjecture.

Our proofs of both Bertrand's conjectures were obtained
independently of the work of Goel
\cite[Theorems~1.1 and~1.3]{Goel2026}.
Related and more general results on joint transcendence
degrees and periods of $1$-motives have been obtained
by Long and Le Blanc
\cite{LongLeBlanc2026,LongLeBlancPeriods2026}.

Our approach is based on imposing algebraic equations
that locally isolate a point on a comparison graph.
The gap conclusion of the finite-precision comparison
theorem also yields a quantitative refinement.

For an algebraic argument put
\[
 \mathcal J(q)=(J(q),DJ(q),D^2J(q)),\qquad
 \theta=2\pi i.
\]
Multiplicative dependence is an equivalence relation on the set
of algebraic arguments: if $z,z'$ are logarithms of $q,q'$,
respectively, it is equivalent to the nonzero classes of $z,z'$
spanning the same rational line in $\C/\Q\theta$.
In fact, one can exponentiate a rational linear relation after
clearing its denominators, and the converse follows from the
kernel of the exponential map.
The classes are nonzero since $\Re z,\Re z'<0$.

\begin{theorem}\label{thm:main}
Assume the comparison theorem of
\cite[Theorem~7.6(ii)]{OpenAI}.
Let $q_1,\ldots,q_n$ be algebraic arguments, where $n\geq1$,
and let $I\subseteq\{1,\ldots,n\}$ contain exactly one
index from each multiplicative dependence class.
Choose logarithms $z_i$ of $q_i$ and any finite list of logarithms
$\ell_1,\ldots,\ell_b$ of nonzero algebraic numbers.
Let $\theta,L_1,\ldots,L_r$ be any rational basis of the span of
\[
 \theta,z_1,\ldots,z_n,\ell_1,\ldots,\ell_b
\]
containing $\theta$.
Then the indexed tuple
\[
 v=(\theta,L_1,\ldots,L_r,\mathcal J(q_h):h\in I)
\]
is algebraically independent over $\Qbar$.

Writing $k=|I|$,
$F=\Qbar(\theta,L_1,\ldots,L_r)$, and
\[
 K=\Qbar(\mathcal J(q_i):1\leq i\leq n),
\]
and writing $FK$ for the compositum of $F$ and $K$ in $\C$,
we have
\[
 \trdeg_{\Qbar}K=3k,\qquad
 \trdeg_{\Qbar}FK=1+r+3k,\qquad
 \trdeg_F FK=3k.
\]
\end{theorem}

The independence of $v$ also follows from Goel's joint inequality
\cite[Theorem~1.1]{Goel2026}. Take $\tau_h=z_h/\theta$ for $h\in I$
and use $L_1,\ldots,L_r$ as the exponential arguments.
As in the proof of Proposition~\ref{prop:independence}, the $\tau_h$
lie in distinct non-CM orbits, so the lower bound is $1+r+3k$.

The distinction between pairwise and joint multiplicative
independence is essential.
For example, for the arguments $1/2,1/4,1/3,1/6$ there are
three multiplicative dependence classes, whereas the logarithms
span a space of dimension two modulo $\Q\theta$.
With no additional logarithms, Theorem~\ref{thm:main} gives
transcendence degrees $9$ and $12$ for the modular field and
its compositum with the logarithmic field, respectively.

\begin{corollary}\label{cor:bertrand}
Under the hypothesis of Theorem~\ref{thm:main},
Conjectures~\ref{conj:derivatives} and~\ref{conj:values} hold.
\end{corollary}

The proof has two parts.
First, for each representative argument we use an elliptic curve
whose lattice is generated by $1$ and $z_i/\theta$.
The first row of its period matrix, together with a constant
Kummer system, determines the lattice locally by algebraic
equations.
The comparison theorem therefore bounds the transcendence
degree from below by the dimension of a mixed Mumford--Tate
group.
Second, the classical modular equations and their first two
derivatives account for the algebraic dependence within each
class.
Figure~\ref{fig:dependencies} summarizes the dependencies.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=6mm and 10mm,
  every node/.style={
    draw,
    rounded corners=2pt,
    align=center,
    font=\small,
    inner sep=4pt,
    text width=36mm
  },
  >={Stealth[length=2mm]}
]
  \node (a)
  {Comparison theorem\\
   \cite[Theorem~7.6(ii)]{OpenAI}};

  \node[below=of a] (b)
  {Isolated graph points\\
   Lemma~\ref{lem:isolation}};

  \node[right=of b] (c)
  {Kummer systems\\
   Lemma~\ref{lem:kummer}};

  \node[below=of b] (d)
  {Elliptic periods\\
   Proposition~\ref{prop:independence}};

  \node[right=of d] (e)
  {Modular equations\\
   Lemma~\ref{lem:transfer}};

  \node[below=of d, xshift=25mm] (f)
  {Main theorem\\
   Theorem~\ref{thm:main}};

  \node[below=of f] (g)
  {Bertrand's conjectures\\
   Corollary~\ref{cor:bertrand}};

  \draw[->] (a) -- (b);
  \draw[->] (b) -- (c);
  \draw[->] (b) -- (d);
  \draw[->] (c.south west) -- (d.north east);
  \draw[->] (d) -- (f);
  \draw[->] (e) -- (f);
  \draw[->] (f) -- (g);
\end{tikzpicture}
\caption{Logical dependencies in the proof of the main theorem.}
\label{fig:dependencies}
\end{figure}

Section~\ref{sec:comparison} derives the period inequality
used here.
Section~\ref{sec:periods} computes the relevant groups and
applies the inequality to elliptic periods.
Section~\ref{sec:relations} proves the main theorem,
identifies the relations between different arguments and
establishes the two conjectures; Corollary~\ref{cor:ideal}
describes the ideal of relations across different classes.
Section~\ref{sec:quantitative} gives a quantitative refinement
in Proposition~\ref{prop:quantitative}.

\subsection*{Lean formalization}
Theorem~\ref{thm:main} and Corollary~\ref{cor:bertrand} are
formalized in Lean~4 with Mathlib as \texttt{bertrand\_main}
and \texttt{bertrand\_corollary} in the namespace \texttt{Bertrand325}.
Both take \texttt{OpenAIComparison76iiGeometric} as an explicit
hypothesis. This hypothesis encodes the lifting assertion and
the tangent-space consequence of the submersion assertion
of \cite[Theorem~7.6(ii)]{OpenAI} for standard points on the
comparison graph in setting~$\mathrm{U}$ at $g=1$ and a fixed
infinite scale.
The comparison theorem itself is not proved in this formalization.
The \href{https://github.com/QuanyuTang-alt/bertrand-3-25-lean-palomar/tree/7c4facdec5eca46d6b7b1812dab96592ceef8603}{source code}
includes adaptations of code from
\href{https://github.com/openai/math}{OpenAI} and
\href{https://github.com/TianyiPeng/fermats-last-theorem}{Tianyi Peng}.

\subsection*{Statement on AI usage}
The authors acknowledge the use of AI tools for
exploratory discussions and language refinement
during the preparation of this work. The initial draft of the proof was generated by OpenAI's
GPT-6.3 Astra. The authors subsequently reorganized and
made minor revisions to the proof, consulted and verified
the relevant references, and developed the Lean~4 formalization
with Codex, building on an earlier formalization using Doubao.

\section{Isolated points on comparison graphs}
\label{sec:comparison}

We first isolate the consequence of
\cite[Theorem~7.6(ii)]{OpenAI}
that will be used throughout.
In the terminology of that paper, a path-geometric system
is a compatible Betti, de Rham and arithmetic system admitting,
on a dense open after a finite \'etale cover, a presentation
as a subquotient of finite sums of the top cohomology of smooth
affine families with the specified coefficient systems and Tate
twists; see \cite[Definition~6.7]{OpenAI}.
We use only the unit coefficient system $\Q(0)$.
The systems below have such presentations.

Fix a path-geometric system $V$ on a smooth algebraic
variety $S$ over $\Qbar$.
We work after taking level and adjoining a separate Tate
summand, as required in \cite[Sections~6.2 and~7.6]{OpenAI}.
Choose one of the sector markings and the corresponding
algebraic affine frame charts of that paper.

In the chosen algebraic de Rham frame and flat Betti
marking, write $c(x)$ for the comparison matrix.
We may also include finitely many auxiliary coordinates
$w$, which are unrestricted by the comparison graph itself.
A point of the graph is thus a tuple
$p=(x,c(x),w)$, with the inverse matrix coordinates and
the necessary boundary inverses included in the affine
chart.

Write $\Qbar(p)$ for the field generated over $\Qbar$
by the coordinates of $p$.
Let $\MT(V_x)$ denote the Mumford--Tate group of the
fiber $V_x$, namely, the Tannakian fundamental group of
the category of rational mixed Hodge structures generated
by $V_x$, with respect to the underlying rational vector
space functor; see \cite[Section~2.3]{Jossen}.

\begin{lemma}\label{lem:isolation}
Assume \cite[Theorem~7.6(ii)]{OpenAI}.
Suppose that a fixed point $p=(x,c(x),w)$ is an isolated point
of the intersection of the local comparison graph with the
common zero set of finitely many polynomials over $\Qbar$.
Then
\[
 \trdeg_{\Qbar}\Qbar(p)\geq\dim\MT(V_x).
\]
Moreover, in setting~$\mathrm{U}$ of \cite{OpenAI},
at every positive infinite scale $u$ and precision exponent
$g=1$, the point $p$ itself has gap in the sense of that paper.
\end{lemma}

\begin{proof}
We recall the definitions needed for the application.
Work in a countably saturated elementary enlargement of the
ordinary complex analytic and algebraic data.
At an infinite scale $u$, an algebraic list is low if its length,
polynomial degrees, common coefficient field degree and
absolute logarithmic heights are all at most $u^{o(1)}$
(meaning bounded by $u^\varepsilon$ for every standard
$\varepsilon>0$).
At precision $g=1$, a number is moderate if its $\log^+$ modulus
is at most $u^{1+o(1)}$ (with $\log^+0=0$);
a number is negligible if it is zero or its modulus is at most
$\exp(-u^{1+\delta})$ for some standard $\delta>0$.
Two moderate tuples have the same residue if their coordinate
differences are negligible.
A representative has gap if every low polynomial taking a
negligible value at it vanishes there.
The exact low locus of a point is the smallest relatively
closed low algebraic subvariety of the ambient chart
containing that point.
Its existence and uniqueness are established in
\cite[Lemma~7.3]{OpenAI}.
The residue low locus is the common exact low locus of
representatives of the residue having gap; its low equations
are precisely those taking negligible values on the residue.
See \cite[Sections~7.1, 7.4 and~7.5]{OpenAI}.

The fixed point $p$ is moderate.
Let $Y$ be its residue low locus and $X$ that of its base
coordinate $x$.
By the comparison theorem there is a point $p'$ on the graph,
in the continued marking, having the same residue as $p$
and having gap.
Each of the fixed polynomials in the hypothesis is low;
its value at $p'$ is negligible and hence zero.
Since $p'$ is infinitesimally close to $p$, local isolation,
by transfer, implies $p'=p$.
In particular $p$ has gap.

Since $p$ has gap, Lemma~7.5 of \cite{OpenAI} identifies
$Y$ with the exact low locus of $p$. Its base subtuple $x$
also has gap, and $X$ is the exact low locus of $x$.

Let $Z$ and $Z_0$ be the Zariski loci over $\Qbar$ of the
ordinary points $p$ and $x$, respectively, in the chosen
algebraic charts.

We claim that $Y$ and $X$ are the internal extensions of
$Z$ and $Z_0$, respectively. Indeed, the defining ideals of
$Z$ and $Z_0$ have fixed finite generating sets over
$\Qbar$, whose elements are low at every infinite scale.
Conversely, by transfer, every internal polynomial over
the enlarged field of algebraic numbers that vanishes at
$p$ belongs to the internal extension of the defining
ideal of $Z$. The same argument applies to $x$ and $Z_0$.
The assertion follows from the characterization of exact
low loci in \cite[Lemma~7.3]{OpenAI}.

The point $x$ belongs to the smooth locus of $Z_0$,
since it is Zariski generic over $\Qbar$ in $Z_0$,
and hence belongs to the smooth locus of $X$ by transfer.
Let $M_X$ denote the generic Mumford--Tate group on $X$ in this
marking, with the Tate summand retained.
In each of the fixed tensor constructions of
\cite[Lemma~6.1]{OpenAI}, the generic Hodge vectors
on the ordinary marked smooth germ of $Z_0$ at $x$
are precisely the rational vectors that are Hodge
throughout that germ; see
\cite[Section~6.1]{OpenAI}.
This characterization transfers to the corresponding
internal germ of $X$. In particular, every generic Hodge
vector on $X$ belongs to the internal extension of the
rational Hodge subspace at $x$. Taking pointwise
stabilizers in these tensor constructions gives
\[
 \MT(V_x)\subseteq M_X
\]
after extension of scalars to the enlarged field.

The submersion assertion of the comparison theorem
therefore gives
\[
 \dim Y\geq\dim M_X\geq\dim\MT(V_x).
\]
Since dimension is preserved under extension of
algebraically closed fields, we obtain
\[
 \trdeg_{\Qbar}\Qbar(p)
 =\dim Z
 =\dim Y
 \geq\dim\MT(V_x).
\]
This completes the proof.
\end{proof}

\section{Kummer systems and elliptic periods}
\label{sec:periods}

\subsection{Logarithms of algebraic numbers}
We write $\Gm$ and $\Ga$ for the multiplicative and
additive algebraic groups, respectively.
Let $\theta,L_1,\ldots,L_r$ be rationally independent,
where each $L_a$ is a logarithm of a nonzero algebraic number
$\alpha_a$.
In particular, none of the $\alpha_a$ is a root of unity.
Use the constant Kummer path systems from $1$ to $\alpha_a$,
and identify their Tate subobjects by taking the quotient of
their direct sum by the differences of these subobjects.
The resulting mixed Hodge structure $V_{\log}$ is an extension
\[
 0\longrightarrow\Q(1)
 \longrightarrow V_{\log}
 \longrightarrow\Q(0)^r
 \longrightarrow0.
\]
In the path convention, the comparison matrix and Hodge
filtration are described by
\[
 C_{\log}=
 \begin{pmatrix}
 \theta&L\\
 0&I_r
 \end{pmatrix},
 \qquad
 F^0(V_{\log})_{\C}
 =\ker(\theta,L_1,\ldots,L_r).
\]
Here $L=(L_1,\ldots,L_r)$ is a row vector, $I_r$ is the
identity matrix of size $r$, $\Q(m)$ denotes the Tate
structure of weight $-2m$, and $F^\bullet$ is the decreasing
Hodge filtration in Betti coordinates.

These systems admit path-geometric presentations by means
of the smooth affine suspension described in
\cite[Section~10.1]{OpenAI}.
More precisely, for $\alpha\neq0,1$, consider the smooth
affine surface
\[
 X_\alpha=\{(x,y,z):xy=(z-1)(z-\alpha),\ z\neq0\}.
\]
There is an isomorphism
\[
 H^2(X_\alpha)(1)
 \simeq H^1(\Gm,\{1,\alpha\})
\]
compatible with the Betti, de Rham and arithmetic
realizations.

Indeed, let $D_x$ and $D_y$ be the divisors on $X_\alpha$
defined by $x=0$ and $y=0$, respectively.
Each is a disjoint union of two affine lines, and they
meet transversely at two points.
The long exact sequence of the pair gives
\[
 H^2(X_\alpha,D_y)\simeq H^2(X_\alpha).
\]
By purity and the relative Gysin sequence, removing
$D_x$ from the pair does not change its cohomology:
the relevant support terms are the cohomology groups
of two affine lines relative to their origins, which
vanish.
The remaining pair is isomorphic to
\[
 \bigl(\Gm\times\Gm,\,
       \Gm\times\{1,\alpha\}\bigr).
\]
The relative K\"unneth formula consequently gives
\[
 H^2(X_\alpha)
 \simeq \Q(-1)\otimes H^1(\Gm,\{1,\alpha\}).
\]

The relative cohomology has determinant $\Q(-1)$.
Thus its dual, which is the Kummer path system, is
isomorphic to its Tate twist by $(1)$ and hence to
$H^2(X_\alpha)(2)$.
Taking direct sums and the quotient identifying the Tate
lines preserves path-geometricity by
\cite[Definition~6.7]{OpenAI}.

For $r=0$ we simply take $V_{\log}=\Q(1)$.

\begin{lemma}\label{lem:kummer}
The Mumford--Tate group of $V_{\log}$ has dimension $r+1$.
Assuming \cite[Theorem~7.6(ii)]{OpenAI}, the numbers
$\theta,L_1,\ldots,L_r$ are algebraically independent over
$\Qbar$.
\end{lemma}

\begin{proof}
In the indicated Betti basis the group is contained in the
group of matrices
\[
 \begin{pmatrix}
 t&v\\
 0&I_r
 \end{pmatrix},
 \qquad t\in\Gm,\quad v\in\Ga^r.
\]
It surjects onto the Tate group $\Gm$.
The kernel of this map is a rational vector subgroup of
$\Ga^r$.
If it were proper, some nonzero
\[
 \beta=(\beta_1,\ldots,\beta_r)^{\mathsf t}\in\Q^r
\]
would annihilate it.
Pull back the extension along
$\Q(0)\to\Q(0)^r$, $1\mapsto\beta$.
On the resulting two-dimensional structure the kernel acts
trivially.
Its representation factors through the reductive group $\Gm$
and hence splits in the category of mixed Hodge structures.
A rational Hodge lift of $1$ would have coordinates
$(c,\beta)$ with $c\in\Q$ and would lie in
$F^0(V_{\log})_{\C}$.
This gives
\[
 c\theta+\sum_{a=1}^r\beta_aL_a=0,
\]
contrary to rational independence.
The kernel is therefore all of $\Ga^r$, proving the dimension
formula. This dimension formula is also a special case of
\cite[Proposition~3.4]{Bertolin}.

Apply Lemma~\ref{lem:isolation} to the constant system over
a point, including a Tate summand.
Its comparison graph in the fixed frames is a single point,
whose coordinates generate a field algebraic over
$\Qbar(\theta,L_1,\ldots,L_r)$
(indeed the displayed entries suffice in the given frames).
The lemma gives transcendence degree at least $r+1$.
This is the number of displayed generators.
\end{proof}

\subsection{The elliptic family and its comparison matrix}

\begin{proposition}\label{prop:independence}
Assume the comparison theorem of
\cite[Theorem~7.6(ii)]{OpenAI}.
Let $q_1,\ldots,q_k$ be pairwise multiplicatively independent
algebraic arguments.
Let $\theta,L_1,\ldots,L_r$ be rationally independent logarithms
of nonzero algebraic numbers, including $\theta$, whose rational
span contains a logarithm $z_i$ of each $q_i$.
Then
\[
 \theta,L_1,\ldots,L_r,\mathcal J(q_i)
 \quad(1\leq i\leq k)
\]
are algebraically independent over $\Qbar$.
\end{proposition}

\begin{proof}
Put $\tau_i=z_i/\theta\in\HH$.
By Lemma~\ref{lem:kummer}, the numbers $\theta,L_1,\ldots,L_r$
are algebraically independent over $\Qbar$. See also
\cite[Proposition~3.2]{OpenAISchanuel} for this assertion.
Every $\Q$-linearly independent tuple in their $\Q$-span
extends to a basis of that span and is therefore algebraically
independent over $\Qbar$.
The pairs $(\theta,z_i)$ are rationally independent since
$\Re z_i<0$, and the triples $(\theta,z_i,z_j)$ for $i\neq j$
are rationally independent by multiplicative independence.
Thus $\tau_i$ is transcendental.
If
\[
 \tau_j=\frac{a\tau_i+b}{c\tau_i+d}
\]
for rational $a,b,c,d$ with $ad-bc\neq0$, then
\[
 c z_i z_j+d\theta z_j-a\theta z_i-b\theta^2=0,
\]
a nonzero polynomial relation, which is impossible.
Consequently the elliptic curves
\[
 \mathcal E_i=\C/(\Z+\Z\tau_i)
\]
have no complex multiplication and are pairwise nonisogenous.

Consider the product of the Weierstrass families
\[
 y^2=4x^3-g_2x-g_3
\]
over $g_2^3-27g_3^2\neq0$, and pass to the finite \'etale
level cover required for the comparison theorem.
Use the direct sum of the rational first homologies,
the constant Kummer system $V_{\log}$, and the Tate
structure $\Q(1)$.

The first homology systems are path-geometric:
removing the origin from an elliptic curve does not change
its first cohomology, by the Gysin sequence (the class of
the removed point generates the second cohomology), and
its first homology is isomorphic to its first cohomology
twisted by $(1)$ by duality.
The punctured Weierstrass family is smooth and affine of
relative dimension one. Its smooth projective Weierstrass
completion, with the section at infinity as boundary,
gives a relative simple normal crossings compactification
over the entire locus $g_2^3-27g_3^2\ne0$.
Together with the construction of $V_{\log}$ this gives
the required path-geometric presentations at the points
under consideration.

At the point corresponding to the lattices $\Z+\Z\tau_i$,
use the de Rham homology frame dual to the cohomology classes
of $dx/y$ and $-x\,dx/y$.
These are a basis: their period matrix is invertible by the
Legendre relation.
In the Betti basis corresponding to the periods $1,\tau_i$,
the matrices are
\[
 C_i=
 \begin{pmatrix}
 1&\tau_i\\
 \eta_{1i}&\eta_{2i}
 \end{pmatrix},
 \qquad
 \eta_{2i}=\tau_i\eta_{1i}-\theta,
\]
where $\eta_{1i}$ and $\eta_{2i}$ are the quasi-periods of
the Weierstrass zeta function $\zeta_{\Lambda_i}$ associated
with the lattice $\Lambda_i=\Z+\Z\tau_i$, defined by
\[
 \zeta_{\Lambda_i}(w+1)-\zeta_{\Lambda_i}(w)=\eta_{1i},
 \qquad
 \zeta_{\Lambda_i}(w+\tau_i)-\zeta_{\Lambda_i}(w)=\eta_{2i}.
\]
The displayed relation between them is the Legendre
relation; see \cite[Section~1.1]{Diaz00}.
The entries follow by integrating $dz$ and $-\wp(z)\,dz$
under uniformization.
The constant Kummer and Tate matrices are $C_{\log}$
and $(\theta)$.
Changes to the sector markings of the comparison theorem
are rational on the Betti side and algebraic over $\Qbar$
on the de Rham side; we may clear the fixed nonvanishing
denominators when imposing algebraic equations.

Write
\[
 z_i=b_i\theta+\sum_a m_{ia}L_a,
 \qquad b_i,m_{ia}\in\Q.
\]
In the algebraic frame space, let $t$ denote the Tate
coordinate, let $l_a$ denote the Kummer logarithm
coordinates, and let $C_{i,uv}$ denote the entries of
the elliptic matrix coordinates.
Impose the equations
\begin{equation}\label{eq:periodconstraints}
 C_{i,11}=1,\qquad
 t C_{i,12}=b_i t+\sum_{a=1}^r m_{ia}l_a
 \quad(1\leq i\leq k).
\end{equation}
On the genuine comparison graph, $t=\theta$ and $l_a=L_a$
are constant.
Equations~\eqref{eq:periodconstraints} therefore force the two
actual periods of the invariant differential to be $1,\tau_i$.
These periods determine the entire lattice, including its scale,
and hence its Weierstrass invariants.
The finite \'etale lift is unique locally and all the remaining
comparison entries are fixed.
Thus the comparison point $p$ is locally isolated as required
in Lemma~\ref{lem:isolation}.

We compute the dimension of the Mumford--Tate group $G$
of the fiber.
By \cite[Section~2, Proposition]{Imai}, the Hodge group of the product
of these nonisogenous, non-CM elliptic curves is the product
of $k$ copies of $\SL_2$.
Its Mumford--Tate group, with the Tate structure included,
has dimension $1+3k$: the weight character adds one common
determinant character.

The group $G$ projects onto this pure group and onto
$\MT(V_{\log})$.
Its unipotent radical maps trivially to the pure group.
It maps onto the translation subgroup $\Ga^r$ of
$\MT(V_{\log})$, since the quotient of $\MT(V_{\log})$
by the image of the unipotent radical is a quotient of the
reductive group obtained from $G$ by dividing out its
unipotent radical, and is therefore reductive.
Conversely the kernel of the projection onto the pure
group embeds in $\Ga^r$, since the total representation
is a direct sum and the Tate character is fixed by the
pure projection.
Hence
\[
 \dim G=1+r+3k.
\]
This computation also follows from
\cite[Corollary~5.5]{Bertolin}, applied to the corresponding
$1$-motive with trivial elliptic components in the map
from its lattice to the semiabelian variety.
Lemma~\ref{lem:isolation} yields
\begin{equation}\label{eq:periodlower}
 \trdeg_{\Qbar}\Qbar(p)\geq1+r+3k.
\end{equation}

For clarity, write
$\sigma_m(n)=\sum_{d\mid n,\,d>0}d^m$
and let $E_2,E_4,E_6$ denote the normalized Eisenstein
series of weights $2,4,6$, respectively, with $E_2$
being quasimodular:
\[
 \begin{aligned}
 E_2(q)&=1-24\sum_{n\geq1}\sigma_1(n)q^n,\\
 E_4(q)&=1+240\sum_{n\geq1}\sigma_3(n)q^n,\\
 E_6(q)&=1-504\sum_{n\geq1}\sigma_5(n)q^n.
 \end{aligned}
\]
For the lattice $\Z+\Z\tau_i$, with
$q_i=e^{\theta\tau_i}$, the classical formulas
\cite[Section~1.1 and Section~1.2.2]{Diaz00} give
\[
 g_{2i}=\tfrac43\pi^4 E_4(q_i),\qquad
 g_{3i}=\tfrac8{27}\pi^6 E_6(q_i),\qquad
 \eta_{1i}=\tfrac13\pi^2 E_2(q_i).
\]
Thus every coordinate of $p$ is algebraic over the field
generated by $\theta,L_1,\ldots,L_r$ and the Eisenstein triples:
the only additional coordinates arise from finite level,
algebraic frames and chart inverses.

The Eisenstein and modular derivative triples generate the
same field over $\Q$ at each of the arguments under
consideration; see also
\cite[Section~1]{Nesterenko} and
\cite[Section~1.2.4]{Diaz00}.
For completeness, we recall the relevant rational
identities.

Ramanujan's differential identities
\cite[Section~7, equation~(30)]{Ramanujan} are
\[
 DE_2=\tfrac{E_2^2-E_4}{12},\qquad
 DE_4=\tfrac{E_2E_4-E_6}{3},\qquad
 DE_6=\tfrac{E_2E_6-E_4^2}{2}.
\]
They give
\[
 J=\frac{1728E_4^3}{E_4^3-E_6^2},
 \qquad
 R=-\frac{DJ}{J}=\frac{E_6}{E_4}.
\]
Since $J(q_i)$ is transcendental by \cite{BDGP},
none of the relevant values $J,E_4,E_6,R,1-1728/J$
vanishes.
Consequently
\[
 E_4=\frac{R^2}{1-1728/J},\qquad
 E_6=RE_4,\qquad
 DR=\frac{E_2R}{6}-\frac{E_4}{2}+\frac{R^2}{3}.
\]
These express $E_2,E_4,E_6$ rationally in $J,DJ,D^2J$;
the converse follows from the same differential identities.

Combining this with \eqref{eq:periodlower}, the field generated
by the tuple in the proposition has transcendence degree at
least $1+r+3k$.
Since this is the number of its entries, the proof is complete.
\end{proof}

\section{Modular equations and the classification of relations}
\label{sec:relations}

The next lemma uses only classical modular function theory
and the Mahler--Manin theorem.

\begin{lemma}\label{lem:transfer}
Let $q,q'$ be multiplicatively dependent algebraic arguments.
There is an integer $s\geq1$ such that
$\Phi_s(J(q),J(q'))=0$ and
\[
 \Q(\mathcal J(q),\mathcal J(q'))
 =\Q(\mathcal J(q),J(q')).
\]
In particular the field on the left is finite over
$\Q(\mathcal J(q))$, of degree at most $\deg_Y\Phi_s$.
\end{lemma}

\begin{proof}
Write $q=e^{\theta\tau}$ and $q'=e^{\theta\tau'}$
with $\tau,\tau'\in\HH$.
Multiplicative dependence gives
\[
 \tau'=\lambda\tau+\mu
\]
with $\lambda\in\Q_{>0}$ and $\mu\in\Q$.
Represent the affine transformation by a primitive integral
matrix of positive determinant $s$.
Its Smith invariants are $1,s$, so it represents a cyclic
isogeny of degree $s$.
The classical theory of modular equations and cyclic
isogenies
\cite[Chapter~V, Sections~1--3]{Lang}
gives the functional identity
\begin{equation}\label{eq:modular}
 \Phi_s(j(w),j(\lambda w+\mu))=0
 \qquad(w\in\HH).
\end{equation}

Put $x_m=D^mJ(q)$ and $y_m=D^mJ(q')$ for $0\leq m\leq2$,
and $H=\Phi_s$.
The polynomial $H(X,Y)$ is irreducible in $\Q(X)[Y]$
by \cite[Chapter~V, Section~2, Theorem~3]{Lang}.
Since $x_0$ is transcendental by \cite{BDGP},
the field isomorphism $\Q(X)\simeq\Q(x_0)$ induced by
$X\mapsto x_0$ preserves this irreducibility.
Characteristic zero implies
\[
 H_Y(x_0,y_0)\neq0.
\]

Apply $\theta^{-1}d/dw$ to \eqref{eq:modular} once and twice
at $w=\tau$.
We obtain
\begin{align}
 H_Xx_1+\lambda H_Yy_1
 &=0,\label{eq:first}\\
 H_Xx_2+\lambda^2H_Yy_2+H_{XX}x_1^2
 +2\lambda H_{XY}x_1y_1+\lambda^2H_{YY}y_1^2
 &=0,\label{eq:second}
\end{align}
where the partial derivatives are evaluated at $(x_0,y_0)$.
Since $\lambda H_Y(x_0,y_0)\neq0$, these equations
determine $y_1$ and then $y_2$ in
$\Q(x_0,x_1,x_2,y_0)$.
The field equality follows, and the degree bound follows
from $H(x_0,y_0)=0$.
\end{proof}

We now prove Theorem~\ref{thm:main}.

\begin{proof}
The representatives $q_h$, $h\in I$, are pairwise
multiplicatively independent.
Proposition~\ref{prop:independence} applies with the chosen
logarithmic basis, since every basis element is a logarithm
of a nonzero algebraic number: exponentiating a rational
linear combination of the original logarithms gives a root
of an algebraic number.
It gives the asserted independence of $v$.

Put
\[
 K_I=\Qbar(\mathcal J(q_h):h\in I).
\]
For every omitted index choose its representative and apply
Lemma~\ref{lem:transfer}.
This shows, without using the comparison theorem, that
\begin{equation}\label{eq:extension}
 K=K_I(J(q_i):i\notin I),\qquad [K:K_I]<\infty.
\end{equation}

The transcendence degrees of $K$ and $FK$ therefore agree
with those of $K_I$ and $FK_I$, respectively.
Independence of $v$ gives $3k$ and $1+r+3k$ for the latter
two fields.
Finally $\trdeg_{\Qbar}F=1+r$, and additivity of transcendence
degree gives
\[
 \trdeg_F FK=3k.
\]
\end{proof}

We next prove Corollary~\ref{cor:bertrand}.

\begin{proof}
If no two arguments are multiplicatively dependent, all of
them are representatives, and Theorem~\ref{thm:main} gives
Conjecture~\ref{conj:derivatives}.

For Conjecture~\ref{conj:values}, independence for two
arguments forces $q_1,q_2$ to be multiplicatively dependent.
By Lemma~\ref{lem:transfer},
\[
 \Phi_s(J(q_1),J(q_2))=0
\]
for some $s$.
The first coordinate is transcendental by \cite{BDGP}.
The ideal of relations over $\Q$ of the pair is therefore
a height-one prime ideal of $\Q[X,Y]$: its quotient has
transcendence degree one.
As $\Q[X,Y]$ is a unique factorization domain, this ideal
is generated by the irreducible polynomial $\Phi_s$.
Any irreducible polynomial in the ideal is a nonzero rational
multiple of $\Phi_s$.
\end{proof}

The main theorem also describes how the algebraic relations
for a finite list separate according to its multiplicative
dependence classes.

\begin{corollary}\label{cor:ideal}
Under the hypothesis of Theorem~\ref{thm:main}, let
$C_1,\ldots,C_k$ be the classes of indices.
For each $\nu$ let $\mathfrak a_\nu$ be the ideal over $\Qbar$
of polynomial relations of
\[
 (\mathcal J(q_i):i\in C_\nu).
\]
In the ring
\[
 R=\Qbar[T_0,\ldots,T_r,
 X_{i,m}:1\leq i\leq n,\ 0\leq m\leq2],
\]
the ideal of polynomial relations of the tuple
\[
 (\theta,L_1,\ldots,L_r,\mathcal J(q_i):1\leq i\leq n)
\]
is $\sum_{\nu=1}^k\mathfrak a_\nu R$.
\end{corollary}

\begin{proof}
Let $V_\nu$ be the Zariski locus over $\Qbar$ of the subtuple
for $C_\nu$.
It is irreducible of dimension three by
Theorem~\ref{thm:main} and \eqref{eq:extension}.
The Zariski locus of the full tuple lies in
\[
 \A^{r+1}\times\prod_{\nu=1}^k V_\nu.
\]
This product is irreducible over the algebraically closed
field $\Qbar$ and has dimension $1+r+3k$.
The full locus has the same dimension by
Theorem~\ref{thm:main}, so the inclusion is equality.
The ideal of the product is the sum of the extended ideals.
\end{proof}

\begin{remark}
Within a class, fix a representative $h$ and let $A$ be the
$\Qbar$-algebra generated by the zeroth-order values $J(q_i)$
in that class.
Its fraction field is finite over $\Qbar(J(q_h))$ by
Lemma~\ref{lem:transfer}.
The two representative derivatives are algebraically
independent over this fraction field by
Theorem~\ref{thm:main}.

For each nonrepresentative index use its modular polynomial
$H_i$ and rational slope $\lambda_i$ as in the lemma.
Localize $A$ at the product of the nonzero values
\[
 H_{i,Y}(J(q_h),J(q_i)).
\]
Equations~\eqref{eq:first} and~\eqref{eq:second}
then eliminate all other derivative coordinates.
Consequently the localized full class algebra is a polynomial
algebra in the two representative derivatives over the
localized zeroth-order algebra.

This does not assert that the pairwise modular equations
generate the entire zeroth-order ideal: the intersection
of modular correspondences can have several components.
\end{remark}

\section{A quantitative estimate}
\label{sec:quantitative}

We retain the notation and assumptions of
Theorem~\ref{thm:main}.
Put $N=1+r+3k$.
For a polynomial
\[
 P=\sum_{\boldsymbol m}a_{\boldsymbol m}
 X^{\boldsymbol m}
 \in\Qbar[X_1,\ldots,X_N],
\]
write
\[
 d(P)=[\Q(a_{\boldsymbol m}:\boldsymbol m):\Q]
\]
for the degree of the field generated by its coefficients,
and write
\[
 h_{\mathrm{aff}}(P)
 =h([1:(a_{\boldsymbol m})_{\boldsymbol m}])
\]
for its absolute affine logarithmic coefficient height,
where $h$ denotes the absolute logarithmic Weil height.

\begin{proposition}\label{prop:quantitative}
Under the hypothesis of Theorem~\ref{thm:main}, there is
a constant $C>0$, depending on $v$, such that for every
real $T\geq2$ and every nonzero polynomial
$P\in\Qbar[X_1,\ldots,X_N]$ satisfying
\[
 \max\{\deg P,d(P),h_{\mathrm{aff}}(P)\}\leq T,
\]
one has
\[
 |P(v)|>\exp(-T^C).
\]
\end{proposition}

\begin{proof}
Use the comparison point of Proposition~\ref{prop:independence}
for the representatives.
In the algebraic base and de Rham frame coordinates,
the entries of $v$ are rational functions regular at that point:
the Eisenstein values are recovered from $g_2,g_3,\eta_1$
and the Tate entry, and Ramanujan's identities express the
modular derivative triples in them.
The logarithms are Kummer entries.

Include $v$ as auxiliary coordinates of the comparison graph,
imposing the equations equating these coordinates to those
rational functions, after clearing denominators nonzero at
the point.
Together with \eqref{eq:periodconstraints}, these equations
isolate the augmented point locally.
By Lemma~\ref{lem:isolation} this point has gap at every
infinite scale with precision $g=1$.

Suppose the stated estimate fails.
For each positive integer $j$ choose $T_j\geq2$ and a nonzero
polynomial $P_j$ satisfying the complexity bounds and
\[
 0<|P_j(v)|\leq\exp(-T_j^{2j});
\]
the strict positivity follows from Theorem~\ref{thm:main}.

In an ultrapower along a nonprincipal ultrafilter on the
positive integers, set
\[
 u=[T_j^j]\qquad\text{and}\qquad P=[P_j].
\]
The scale $u$ is infinite, and $P$ is low: its degree,
coefficient field degree and height are at most
$[T_j]=u^{o(1)}$.
The number of coefficients is also low since the number of
variables is fixed.
Its value at the fixed auxiliary tuple is negligible, since
\[
 |P(v)|\leq\exp(-u^2).
\]
Gap forces $P(v)=0$, contradicting the strict positivity by
transfer.
\end{proof}

For comparison, Nesterenko
\cite[Theorem~2]{Nesterenko} obtained an unconditional
quantitative measure of algebraic independence for triples
associated with a single modular argument, with an explicit
degree--height dependence for integer polynomials.
Under the comparison hypothesis,
Proposition~\ref{prop:quantitative} gives a joint estimate
for modular values and their derivatives at representatives
of distinct multiplicative dependence classes, together
with the logarithmic coordinates $\theta,L_1,\ldots,L_r$.


\begin{thebibliography}{99}

\bibitem{BDGP}
K.~Barr\'e-Sirieix, G.~Diaz, F.~Gramain and G.~Philibert,
Une preuve de la conjecture de Mahler--Manin,
\emph{Invent. Math.} \textbf{124} (1996), 1--9.

\bibitem{Bertolin}
C.~Bertolin,
P\'eriodes de $1$-motifs et transcendance,
\emph{J. Number Theory} \textbf{97} (2002), 204--221.

\bibitem{Bertrand76}
D.~Bertrand,
S\'eries d'Eisenstein et transcendance,
\emph{Bull. Soc. Math. France} \textbf{104} (1976),
309--321.

\bibitem{Bertrand78}
D.~Bertrand,
Fonctions modulaires, courbes de Tate et ind\'ependance
alg\'ebrique,
\emph{S\'eminaire Delange--Pisot--Poitou.
Th\'eorie des nombres} \textbf{19}
(1977--1978), no.~2, exp.~36, 1--11.

\bibitem{Bertrand97}
D.~Bertrand,
Theta functions and transcendence,
\emph{Ramanujan J.} \textbf{1} (1997), 339--350.

\bibitem{Diaz97}
G.~Diaz,
La conjecture des quatre exponentielles et les conjectures
de D. Bertrand sur la fonction modulaire,
\emph{J. Th\'eor. Nombres Bordeaux} \textbf{9}
(1997), 229--245.

\bibitem{Diaz00}
G.~Diaz,
Transcendance et ind\'ependance alg\'ebrique:
liens entre les points de vue elliptique et modulaire,
\emph{Ramanujan J.} \textbf{4} (2000), 157--199.

\bibitem{Goel2026}
D.~Goel,
The multi-point modular Schanuel conjecture and
Bertrand's (1997) conjectures are true,
preprint, 2026,
\url{https://hexagonmath.org/2612.01609v1}.

\bibitem{Imai}
H.~Imai,
On the Hodge groups of some abelian varieties,
\emph{Kodai Math. Sem. Rep.} \textbf{27} (1976),
367--372.

\bibitem{Jossen}
P.~Jossen,
On the Mumford--Tate conjecture for $1$-motives,
\emph{Invent. Math.} \textbf{195} (2014), 393--439.

\bibitem{Lang}
S.~Lang,
\emph{Elliptic Functions},
2nd ed., Graduate Texts in Mathematics, vol.~112,
Springer-Verlag, New York, 1987.

\bibitem{LongLeBlanc2026}
C.~D.~Long and A.-A.~Le Blanc,
Relative Schanuel for several elliptic curves,
preprint, 2026,
\url{https://hexagonmath.org/2612.01619v1}.

\bibitem{LongLeBlancPeriods2026}
C.~D.~Long and A.-A.~Le Blanc,
The Grothendieck--Andr\'e period conjecture for arbitrary
$1$-motives,
preprint, 2026,
\url{https://hexagonmath.org/2612.01652v1}.

\bibitem{Nesterenko}
Yu.~V.~Nesterenko,
Modular functions and transcendence questions,
\emph{Sb. Math.} \textbf{187} (1996), 1319--1348.

\bibitem{NP}
Yu.~V.~Nesterenko and P.~Philippon (eds.),
\emph{Introduction to Algebraic Independence Theory},
Lecture Notes in Mathematics, vol.~1752,
Springer-Verlag, Berlin, 2001.

\bibitem{OpenAI}
OpenAI,
Effective Zilber--Pink for mixed Shimura varieties,
preprint, 11 December 2026 edition,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026/paper.pdf}
{fixed manuscript version}.

\bibitem{OpenAISchanuel}
OpenAI,
Schanuel's conjecture,
preprint, 11 December 2026 edition,
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Schanuels-conjecture-December-11-2026/paper.pdf}
{fixed manuscript version}.

\bibitem{Ramanujan}
S.~Ramanujan,
On certain arithmetical functions,
\emph{Trans. Cambridge Philos. Soc.} \textbf{22}
(1916), 159--184.

\bibitem{Waldschmidt97}
M.~Waldschmidt,
Sur la nature arithm\'etique des valeurs de fonctions
modulaires,
S\'eminaire Bourbaki, Exp.~824,
\emph{Ast\'erisque} \textbf{245} (1997), 105--140.

\bibitem{Waldschmidt04}
M.~Waldschmidt,
Open Diophantine problems,
\emph{Mosc. Math. J.} \textbf{4} (2004), 245--305.

\end{thebibliography}
\end{document}